\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{784032}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Shared neighbors of leaves},pdfauthor={Jaden Wong},pdfsubject={Occupancy laws for labelled trees with a prescribed leaf count}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\E}{\mathbb E}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Random trees}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Shared neighbors of leaves\par}
\vspace{.55em}
\noindent{\Large Occupancy laws for labelled trees with a prescribed leaf count\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05C05}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Choose a uniform labelled tree conditional on having $\ell$ leaves and $m$ other vertices. We count pairs of leaves with a common neighbor. A word encoding gives exact moments and the probabilities of zero and one such pair. When $\ell/m^{2/3}$ tends to a positive constant $c$, the count tends to a Poisson variable of mean $c^3$. The proof uses a ratio estimate for set partitions near the diagonal, obtained by counting positions in nonsingleton blocks.
\end{abstract}
\section{A collision among leaves}
A tree with exactly two leaves is a path. Except in the three-vertex path, the leaves have different neighbors. At the other extreme a star places every leaf at the same vertex. Between these examples the number of leaves alone gives little information about how they share their neighbors.

Let $m\ge2$ and $\ell\ge2$. Take a uniform tree on $m+\ell$ distinct labels conditional on exactly $\ell$ leaves. For an internal vertex $v$ let $d_v$ be its number of leaf neighbors. We study
\[
 X=\sum_v\binom{d_v}{2}.
\]
Thus three leaves meeting at a vertex contribute three. We can fix the leaf set in advance since relabelling preserves the statistic and acts transitively on the possible leaf sets.

If the leaves chose their neighbors independently among $m$ possibilities the expected count would be $\binom\ell2/m$. This overlooks a constraint. After deleting the leaves the remaining tree has endpoints, and each endpoint must have received at least one leaf to keep it internal. The constraint changes the collision scale.

\section{A word with no absent letters}
Deleting all leaves leaves a tree on the $m$ internal vertices. Paths between retained vertices have no leaf in their interior, which proves connectivity. Encode this tree by its Pr\"ufer word of length $m-2$. Append the neighbors of the deleted leaves in increasing order of leaf label. Write
\[
 N=m+\ell-2,\qquad s=N-m=\ell-2.
\]
We use the usual labelled-tree encoding, as reviewed in \cite{cayley}. Repeatedly remove the least current leaf and record its neighbor until two vertices remain. The inverse joins the least remaining vertex absent from the unread word to the next recorded letter, removes that vertex and proceeds. The last two vertices are joined together. Each vertex occurs its degree minus one times in the word.

\begin{lem}
For fixed leaf set the concatenated word is uniform on the length $N$ words using every internal label at least once.
\end{lem}
\begin{proof}
A vertex absent from the first part has degree one in the internal tree. It needs a neighbor in the deleted set, which is exactly an appearance in the second part. Vertices already present in the first part have degree at least two regardless of the attachments. Thus the condition is necessary and sufficient. Decoding the first part and attaching the leaves according to the second gives a unique inverse. The argument includes $m=2$, with empty first part.
\end{proof}
Write $S(a,b)$ for the number of partitions of $a$ positions into $b$ nonempty unlabelled blocks, zero for impossible arguments. The word count is $Z=m!S(N,m)$. After forgetting letter names the positions therefore form a uniform partition. The last $\ell$ positions are distinguished and $X$ counts pairs of these positions in the same block.

\section{Exact formulas}
Put $R_q=S(N-q,m)/S(N,m)$ and $b=\binom\ell2$. Specifying that certain positions have equal letters amounts to identifying positions before partitioning. If the identifications reduce their total number by $q$, their joint probability is $R_q$.
\begin{prop}
The first two factorial moments are
\[
 \E X=bR_1,\qquad \E[X(X-1)]=b(b-1)R_2.
\]
\end{prop}
\begin{proof}
Each candidate pair requires a single identification. Two distinct pairs require two identifications whether they are disjoint or have one position in common. Sum over ordered choices of the two pairs.
\end{proof}
This gives the variance by adding the mean to the second expression and subtracting the squared mean. To compute the probabilities near zero let
\[
 U(k)=(m)_k\sum_{j=0}^{m-k}(-1)^j\binom{m-k}{j}(m-j)^{m-2},
\]
where $(m)_k=m!/(m-k)!$ for $k\le m$ and $U(k)=0$ for $k>m$. Then
\[
 \Pr(X=0)=U(\ell)/Z,\qquad
 \Pr(X=1)=bU(\ell-1)/Z .
\]
Indeed $k$ distinct groups of distinguished positions receive distinct letters in $(m)_k$ ways. The remaining $m-k$ letters must appear in the initial word, and excluding each possible set of missing letters gives the alternating sum. For exactly one pair first choose its two positions and identify them. All other distinguished positions must then have distinct letters different from the chosen one.

\section{An estimate near the diagonal}
The following estimate is convenient when the number of extra positions grows more slowly than the number of blocks.
\begin{lem}
For $1\le s=o(m)$ and $N=m+s$,
\[
 R_1=\frac{2s}{Nm}\left(1+O(s/m)\right).
\]
For each fixed $q$ when also $s\to\infty$ we have $R_q\sim(2s/m^2)^q$.
\end{lem}
\begin{proof}
Let $W$ count positions in blocks of size at least two. To count partitions in which a particular position has this property, remove it and choose one of the $m$ remaining blocks for reinsertion. Thus $\E W=NmR_1$. A block of size $j\ge2$ uses $j-1$ units of excess and contributes $j\le2(j-1)$ positions. Hence $W\le2s$ and $R_1\le2s/(Nm)$.

The deficit $2s-W$ sums $j-2$ over these blocks. This is bounded by the number of triples in common blocks, with expectation $\binom N3R_2$. Applying the upper bound just proved twice at consecutive lengths yields
\[
 R_2\le\frac{2s}{Nm}\frac{2(s-1)}{(N-1)m}.
\]
For $s=1$ the left hand side vanishes directly. Consequently $\E(2s-W)=O(s^2/m)$, proving the first assertion. Multiplying the consecutive ratios for fixed $q$ proves the second.
\end{proof}

\section{The critical number of leaves}
\begin{thm}
If $m\to\infty$ and $\ell/m^{2/3}\to c\in(0,\infty)$ then $X$ converges in law to a Poisson variable of mean $c^3$.
\end{thm}
\begin{proof}
Fix $r\ge1$. Expand the falling factorial $(X)_r$ over ordered selections of $r$ distinct leaf pairs. Draw the pairs as edges on the involved leaf positions. If there are $v$ vertices and $a$ connected components the required equality probability is $R_{v-a}$ since each component contracts to a single position.

Disjoint pairs give
\[
 \frac{(\ell)_{2r}}{2^r}R_r\sim(\ell^3/m^2)^r\longrightarrow c^{3r}.
\]
For every other pattern at least one component has three or more vertices and the others have at least two. Thus $v>2a$. For each of the finitely many patterns the contribution is bounded by a constant depending on $r$ times
\[
 \ell^v(\ell/m^2)^{v-a}
 =O\big(m^{(4a-2v)/3}\big)=o(1).
\]
This proves convergence of all factorial moments. For completeness the bounded first moments give tightness. Along a converging subsequence the next higher moment gives uniform integrability at each fixed order. The limit therefore has factorial moments $c^{3r}$. Expanding $(1+t)^X$ for the limiting variable and summing nonnegative terms for $t>0$ gives $\exp(c^3t)$, which determines the Poisson law.
\end{proof}

Below the critical scale the upper bound on $R_1$ implies $\Pr(X>0)\to0$. Above that scale with $\ell=o(m)$ the first two moment formulas give $\E X\sim\ell^3/m^2\to\infty$ and $\operatorname{Var}(X)=o((\E X)^2)$. Thus the collision count divided by its mean tends to one in probability.

\lead{Reading the numerical comparison.}
The final column uses $\exp(-\ell^3/m^2)$. At $m=216$ and $\ell=35$ the exact zero probability rounds to $0.49012$ while the limiting expression gives $0.39893$. An error estimate for these sizes would require additional analysis. The code evaluates the integer formulas before division and uses the recurrence $S(n,k)=S(n-1,k-1)+kS(n-1,k)$ obtained by examining the last position.

For orders four through seven the program also decodes every full tree word directly and checks total counts, both probabilities and both moments for the allowed leaf counts. Lean 4.19.0 checked excess arithmetic, the exponent comparison and subtraction twice. The encoding, asymptotics and enumeration remain outside Lean. OpenAI Codex generated the paper and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{12 internal vertices}
The variable $X$ counts unordered leaf pairs with the same neighbor. The last column is the critical scale approximation to the zero probability.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$\ell$&mean&variance&$P_0$&$P_1$&approx.\\\midrule
2&0.00000&0.00000&1.00000&0.00000&0.94596\\
3&0.03846&0.03698&0.96154&0.03846&0.82903\\
4&0.13900&0.12859&0.86427&0.13365&0.64118\\
5&0.31624&0.28217&0.70893&0.27332&0.41977\\
6&0.57925&0.50017&0.51829&0.41065&0.22313\\
7&0.93353&0.78304&0.32900&0.48384&0.09237\\
8&1.38230&1.13065&0.17559&0.45478&0.02857\\
9&1.92730&1.54295&0.07541&0.33841&0.00633\\
10&2.56927&2.02026&0.02438&0.19376&0.00096\\
11&3.30832&2.56329&0.00527&0.08066&0.00010\\
12&4.14415&3.17311&0.00057&0.02182&0.00001\\
\bottomrule\end{tabular}\end{center}
\lead{Scale.} Here $m^{2/3}$ is approximately $5.241$. The probabilities refer to a fixed number of leaves. Repeated rounded sample sizes have been suppressed.
\clearpage\subsection*{16 internal vertices}
The variable $X$ counts unordered leaf pairs with the same neighbor. The last column is the critical scale approximation to the zero probability.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$\ell$&mean&variance&$P_0$&$P_1$&approx.\\\midrule
2&0.00000&0.00000&1.00000&0.00000&0.96923\\
3&0.02206&0.02157&0.97794&0.02206&0.89990\\
4&0.08163&0.07797&0.91947&0.07983&0.77880\\
5&0.18963&0.17689&0.81931&0.17436&0.61368\\
6&0.35377&0.32253&0.68289&0.28984&0.43009\\
7&0.57951&0.51703&0.52559&0.39574&0.26189\\
8&0.87069&0.76133&0.36849&0.45762&0.13534\\
9&1.22996&1.05580&0.23179&0.45323&0.05798\\
10&1.65914&1.40057&0.12849&0.38457&0.02012\\
11&2.15937&1.79571&0.06138&0.27746&0.00552\\
12&2.73138&2.24138&0.02453&0.16765&0.00117\\
13&3.37553&2.73784&0.00787&0.08281&0.00019\\
14&4.09193&3.28547&0.00189&0.03218&0.00002\\
15&4.88051&3.88479&0.00030&0.00925&0.00000\\
\bottomrule\end{tabular}\end{center}
\lead{Scale.} Here $m^{2/3}$ is approximately $6.350$. The probabilities refer to a fixed number of leaves. Repeated rounded sample sizes have been suppressed.
\clearpage\subsection*{24 internal vertices}
The variable $X$ counts unordered leaf pairs with the same neighbor. The last column is the critical scale approximation to the zero probability.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$\ell$&mean&variance&$P_0$&$P_1$&approx.\\\midrule
2&0.00000&0.00000&1.00000&0.00000&0.98621\\
3&0.01000&0.00990&0.99000&0.01000&0.95421\\
4&0.03793&0.03713&0.96230&0.03756&0.89484\\
5&0.09012&0.08713&0.91186&0.08673&0.80492\\
6&0.17161&0.16381&0.83701&0.15649&0.68729\\
7&0.28644&0.26994&0.73985&0.23975&0.55129\\
8&0.43784&0.40738&0.62621&0.32393&0.41111\\
9&0.62839&0.57743&0.50468&0.39350&0.28206\\
10&0.86016&0.78092&0.38510&0.43411&0.17620\\
11&1.13480&1.01837&0.27656&0.43701&0.09919\\
12&1.45360&1.29011&0.18574&0.40201&0.04979\\
13&1.81758&1.59635&0.11583&0.33759&0.02205\\
14&2.22754&1.93722&0.06655&0.25803&0.00853\\
15&2.68408&2.31281&0.03491&0.17864&0.00285\\
16&3.18766&2.72321&0.01654&0.11128&0.00082\\
17&3.73861&3.16852&0.00698&0.06183&0.00020\\
18&4.33715&3.64884&0.00259&0.03029&0.00004\\
19&4.98341&4.16433&0.00082&0.01289&0.00001\\
\bottomrule\end{tabular}\end{center}
\lead{Scale.} Here $m^{2/3}$ is approximately $8.320$. The probabilities refer to a fixed number of leaves. Repeated rounded sample sizes have been suppressed.
\clearpage\subsection*{32 internal vertices}
The variable $X$ counts unordered leaf pairs with the same neighbor. The last column is the critical scale approximation to the zero probability.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$\ell$&mean&variance&$P_0$&$P_1$&approx.\\\midrule
2&0.00000&0.00000&1.00000&0.00000&0.99222\\
3&0.00568&0.00565&0.99432&0.00568&0.97398\\
4&0.02183&0.02156&0.97824&0.02171&0.93941\\
5&0.05249&0.05145&0.94818&0.05135&0.88509\\
6&0.10107&0.09828&0.90191&0.09583&0.80982\\
7&0.17048&0.16439&0.83889&0.15375&0.71537\\
8&0.26315&0.25158&0.76043&0.22076&0.60653\\
9&0.38118&0.36127&0.66961&0.28986&0.49070\\
10&0.52634&0.49452&0.57099&0.35244&0.37660\\
11&0.70011&0.65215&0.47004&0.39976&0.27259\\
12&0.90378&0.83476&0.37236&0.42481&0.18498\\
13&1.13841&1.04278&0.28297&0.42390&0.11701\\
14&1.40492&1.27656&0.20559&0.39755&0.06858\\
15&1.70406&1.53631&0.14231&0.35034&0.03703\\
16&2.03648&1.82222&0.09350&0.28981&0.01832\\
17&2.40272&2.13439&0.05807&0.22465&0.00825\\
18&2.80321&2.47293&0.03394&0.16278&0.00336\\
19&3.23833&2.83791&0.01858&0.10992&0.00123\\
20&3.70836&3.22939&0.00947&0.06891&0.00040\\
21&4.21356&3.64742&0.00447&0.03992&0.00012\\
22&4.75410&4.09208&0.00194&0.02125&0.00003\\
\bottomrule\end{tabular}\end{center}
\lead{Scale.} Here $m^{2/3}$ is approximately $10.079$. The probabilities refer to a fixed number of leaves. Repeated rounded sample sizes have been suppressed.
\clearpage\subsection*{50 internal vertices}
The variable $X$ counts unordered leaf pairs with the same neighbor. The last column is the critical scale approximation to the zero probability.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$\ell$&mean&variance&$P_0$&$P_1$&approx.\\\midrule
2&0.00000&0.00000&1.00000&0.00000&0.99681\\
3&0.00235&0.00235&0.99765&0.00235&0.98926\\
4&0.00917&0.00912&0.99084&0.00915&0.97472\\
5&0.02235&0.02215&0.97777&0.02214&0.95123\\
7&0.07442&0.07320&0.92737&0.07122&0.87180\\
8&0.11623&0.11384&0.88843&0.10778&0.81481\\
9&0.17025&0.16600&0.84016&0.15125&0.74707\\
10&0.23761&0.23059&0.78316&0.19963&0.67032\\
11&0.31931&0.30840&0.71861&0.25007&0.58719\\
12&0.41627&0.40008&0.64822&0.29914&0.50097\\
13&0.52930&0.50619&0.57407&0.34310&0.41528\\
14&0.65914&0.62723&0.49851&0.37839&0.33367\\
16&0.97186&0.91562&0.35260&0.41200&0.19429\\
17&1.15589&1.08360&0.28648&0.40757&0.14013\\
18&1.35903&1.26777&0.22707&0.38933&0.09702\\
19&1.58171&1.46833&0.17536&0.35916&0.06434\\
20&1.82434&1.68545&0.13177&0.31991&0.04076\\
21&2.08727&1.91925&0.09621&0.27503&0.02461\\
22&2.37082&2.16987&0.06816&0.22810&0.01413\\
23&2.67528&2.43738&0.04679&0.18235&0.00770\\
25&3.34790&3.02338&0.01993&0.10402&0.00193\\
26&3.71649&3.34200&0.01232&0.07406&0.00088\\
27&4.10686&3.67775&0.00733&0.05061&0.00038\\
28&4.51917&4.03068&0.00419&0.03315&0.00015\\
29&4.95355&4.40082&0.00230&0.02077&0.00006\\
\bottomrule\end{tabular}\end{center}
\lead{Scale.} Here $m^{2/3}$ is approximately $13.572$. The probabilities refer to a fixed number of leaves. Repeated rounded sample sizes have been suppressed.
\clearpage\subsection*{80 internal vertices}
The variable $X$ counts unordered leaf pairs with the same neighbor. The last column is the critical scale approximation to the zero probability.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$\ell$&mean&variance&$P_0$&$P_1$&approx.\\\midrule
2&0.00000&0.00000&1.00000&0.00000&0.99875\\
4&0.00364&0.00364&0.99636&0.00364&0.99005\\
5&0.00896&0.00893&0.99106&0.00893&0.98066\\
7&0.03038&0.03017&0.96991&0.02985&0.94782\\
8&0.04786&0.04744&0.95293&0.04642&0.92312\\
10&0.09944&0.09814&0.90426&0.09259&0.85535\\
11&0.13468&0.13261&0.87227&0.12179&0.81223\\
13&0.22661&0.22203&0.79352&0.18928&0.70944\\
14&0.28423&0.27776&0.74750&0.22554&0.65132\\
16&0.42487&0.41298&0.64527&0.29649&0.52729\\
17&0.50867&0.49306&0.59070&0.32823&0.46410\\
19&0.70494&0.67946&0.47929&0.37717&0.34242\\
21&0.94153&0.90229&0.37129&0.39959&0.23527\\
22&1.07565&1.02784&0.32077&0.39938&0.18943\\
24&1.37680&1.30797&0.23010&0.37659&0.11533\\
25&1.54429&1.46282&0.19087&0.35534&0.08704\\
27&1.91414&1.80267&0.12567&0.29870&0.04617\\
28&2.11688&1.98785&0.09965&0.26604&0.03239\\
30&2.55884&2.38917&0.05969&0.19899&0.01472\\
31&2.79838&2.60544&0.04504&0.16703&0.00952\\
33&3.31526&3.06949&0.02431&0.11071&0.00364\\
34&3.59286&3.31737&0.01738&0.08736&0.00215\\
36&4.18695&3.84505&0.00837&0.05100&0.00068\\
38&4.83359&4.41551&0.00372&0.02725&0.00019\\
39&5.17685&4.71686&0.00240&0.01924&0.00009\\
\bottomrule\end{tabular}\end{center}
\lead{Scale.} Here $m^{2/3}$ is approximately $18.566$. The probabilities refer to a fixed number of leaves. Repeated rounded sample sizes have been suppressed.
\clearpage\subsection*{125 internal vertices}
The variable $X$ counts unordered leaf pairs with the same neighbor. The last column is the critical scale approximation to the zero probability.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$\ell$&mean&variance&$P_0$&$P_1$&approx.\\\midrule
2&0.00000&0.00000&1.00000&0.00000&0.99949\\
4&0.00151&0.00151&0.99849&0.00151&0.99591\\
6&0.00738&0.00737&0.99263&0.00736&0.98627\\
8&0.02025&0.02017&0.97989&0.01999&0.96776\\
10&0.04253&0.04228&0.95815&0.04126&0.93800\\
12&0.07643&0.07581&0.92588&0.07210&0.89530\\
14&0.12399&0.12269&0.88224&0.11227&0.83894\\
17&0.22502&0.22175&0.79573&0.18615&0.73020\\
19&0.31463&0.30914&0.72565&0.23968&0.64470\\
21&0.42386&0.41518&0.64807&0.29146&0.55283\\
23&0.55410&0.54101&0.56582&0.33652&0.45901\\
25&0.70665&0.68767&0.48208&0.37023&0.36788\\
27&0.88271&0.85610&0.40016&0.38901&0.28374\\
29&1.08338&1.04710&0.32306&0.39092&0.20995\\
31&1.30967&1.26140&0.25327&0.37604&0.14858\\
33&1.56252&1.49962&0.19249&0.34637&0.10026\\
35&1.84280&1.76233&0.14160&0.30551&0.06431\\
37&2.15130&2.05003&0.10066&0.25797&0.03909\\
39&2.48876&2.36314&0.06904&0.20843&0.02245\\
42&3.05069&2.88125&0.03655&0.13917&0.00872\\
44&3.46336&3.25944&0.02276&0.10039&0.00429\\
46&3.90713&3.66415&0.01360&0.06910&0.00197\\
48&4.38250&4.09563&0.00778&0.04533&0.00084\\
50&4.88994&4.55408&0.00426&0.02830&0.00034\\
52&5.42987&5.03967&0.00222&0.01680&0.00012\\
\bottomrule\end{tabular}\end{center}
\lead{Scale.} Here $m^{2/3}$ is approximately $25.000$. The probabilities refer to a fixed number of leaves. Repeated rounded sample sizes have been suppressed.
\clearpage\subsection*{216 internal vertices}
The variable $X$ counts unordered leaf pairs with the same neighbor. The last column is the critical scale approximation to the zero probability.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$\ell$&mean&variance&$P_0$&$P_1$&approx.\\\midrule
2&0.00000&0.00000&1.00000&0.00000&0.99983\\
5&0.00126&0.00126&0.99874&0.00126&0.99732\\
8&0.00695&0.00694&0.99306&0.00692&0.98909\\
11&0.02012&0.02008&0.98003&0.01983&0.97188\\
14&0.04362&0.04345&0.95716&0.04214&0.94288\\
17&0.08007&0.07964&0.92264&0.07491&0.90005\\
20&0.13195&0.13099&0.87550&0.11778&0.84243\\
23&0.20153&0.19966&0.81581&0.16869&0.77045\\
26&0.29093&0.28761&0.74477&0.22390&0.68611\\
29&0.40215&0.39664&0.66462&0.27836&0.59289\\
32&0.53702&0.52836&0.57850&0.32632&0.49543\\
35&0.69726&0.68427&0.49012&0.36229&0.39893\\
38&0.88446&0.86569&0.40337&0.38198&0.30848\\
41&1.10013&1.07385&0.32184&0.38311&0.22827\\
44&1.34564&1.30983&0.24848&0.36585&0.16109\\
47&1.62229&1.57462&0.18527&0.33278&0.10804\\
50&1.93129&1.86912&0.13317&0.28832&0.06862\\
53&2.27376&2.19411&0.09211&0.23785&0.04113\\
56&2.65075&2.55033&0.06119&0.18674&0.02319\\
59&3.06324&2.93841&0.03897&0.13941&0.01225\\
62&3.51213&3.35893&0.02375&0.09889&0.00605\\
65&3.99829&3.81241&0.01383&0.06658&0.00278\\
68&4.52249&4.29930&0.00768&0.04249&0.00118\\
71&5.08548&4.82001&0.00406&0.02568&0.00047\\
74&5.68794&5.37490&0.00204&0.01468&0.00017\\
\bottomrule\end{tabular}\end{center}
\lead{Scale.} Here $m^{2/3}$ is approximately $36.000$. The probabilities refer to a fixed number of leaves. Repeated rounded sample sizes have been suppressed.

\end{document}